%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Signed powers and equidistribution on the circle},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11K16, 11A63, 37A35, 28A80},
  pdfkeywords={times p invariant measures, signed digit expansions, p-adic integers, Hausdorff dimension, ternary digits of powers of two}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Signed powers and equidistribution on the circle]{Signed powers and equidistribution on the circle}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 29, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $6$ of $6$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/signed-powers-equidistribution-circle}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $p$ be a prime and $M$ an infinite set of positive integers prime to $p$. Three conditions on $M$ are equivalent: (i) for each integer $D>0$, the least number of terms $\pm p^e$ summing to $Dm$ tends to infinity along $M$; (ii) the images under multiplication by $m\in M$ of every ergodic circle measure of positive entropy, invariant under multiplication by $p$, converge weakly to Lebesgue measure; and (iii) for every proper set $B$ of digit words of one length containing the zero word, and $0\le\delta\le1$, the $p$-adic $x$ such that words outside $B$ have upper frequency at most $\delta$ in $mx$, for infinitely many or all $m$, form sets of Hausdorff and packing dimension $\min(1,\delta/U)$, where $U$ is the share of words outside $B$. If only finitely many primes divide elements of $M$, these conditions hold, and we find the dimension for infinitely many $m$ and every $B$. For $p=3$, powers of two and $B=\{0,1\}$ it is $\min(1,3\delta)$. Companion page and archive: \url{https://mathdiscoveries.org/results/signed-powers-equidistribution-circle}.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}
Write a $3$-adic integer $x$ in base three and multiply it by $1,2,4,8,\dots$. We measure the set of $x$ for which the digit $2$ is rare in the products. Lagarias~\cite[Conjecture~B]{lag} conjectured that the set of $x$ for which infinitely many products $2^nx$ omit the digit $2$ has Hausdorff dimension zero. Iuzhakov~\cite{iuz} has posted a proof. We allow a positive budget, so the digit $2$ may occupy a proportion at most $\delta$ of the digits. For $0\le\delta\le1$ the answer is $\min(1,3\delta)$, for infinitely many products and for all of them. This is a special case of an equivalence between three conditions on an infinite set $M$ of multipliers prime to a prime $p$.

First, for every integer $D>0$, the products $Dm$ with $m\in M$ need more and more terms when they are written as sums of terms $\pm p^e$. Second, for every ergodic measure of positive entropy on the circle that is invariant under multiplication by $p$, the images under multiplication by $m\in M$ converge to Lebesgue measure. Third, the dimension formula holds for every proper set of free digit words that contains the zero word, with $3$ replaced by the reciprocal of the share of the costly words.

\paragraph{Notation.}
Throughout $p$ is a prime, $\mathcal D=\{0,\dots,p-1\}$, and $M$ is an infinite set of positive integers prime to $p$. For an integer $n$ let $s_p(n)$ be the least number of terms of the form $\pm p^e$ with integer $e\ge0$ that sum to $n$. Terms may repeat and the empty sum is allowed. On the circle $\mathbb T=\mathbb R/\mathbb Z$ let $T_m(z)=mz\bmod1$. For a Borel probability $\mu$ on $\mathbb T$ the pushforward $(T_m)_*\mu$ is the law of $T_m(z)$ for $z$ of law $\mu$. Weak convergence along $M$ means convergence of the integrals of every continuous function as $m\to\infty$ in $M$. Entropy is the measure-theoretic entropy of $T_p$ with logarithms to base $p$.

Each $y\in\mathbb Z_p$ has digits $y_j\in\mathcal D$ with $y=\sum_{j\ge0}y_jp^j$. Distinct points are at distance $p^{-j}$, where $j$ is the first index at which their digits differ. Fix an integer $d\ge1$, a nonempty proper subset $B$ of $\mathcal D^d$ and a real number $0\le\delta\le1$. A word of length $d$ costs zero if it lies in $B$ and one otherwise. Put
\[
 C(y)=\limsup_{N\to\infty}\frac1N\#\{0\le j\le N-d:(y_j,\dots,y_{j+d-1})\notin B\},
\]
the upper frequency of costly words, and $U=1-|B|/p^d$, the cost of a uniformly random word. Let $c=c_B$ be the least mean cost of a periodic digit sequence, where every start modulo the period is counted with wraparound. Write $0^d$ for the word of zeros and identify words of length one with digits. Let
\[
 E_\infty=\{x\in\mathbb Z_p:C(mx)\le\delta\text{ for infinitely many }m\in M\},
\]
and let $E_{\rm all}$ be the set of $x$ with $C(mx)\le\delta$ for all $m\in M$. Hausdorff dimension $\dim_H$ uses the metric above. The upper box dimension of a set is $\limsup_N N^{-1}\log_pn_N$, where $n_N$ counts the residue classes modulo $p^N$ that the set meets, and the packing dimension $\dim_P$ of a set is the infimum, over all countable covers of it, of the supremum of the upper box dimensions of the pieces. The empty set has dimension zero.

We compare four conditions on $M$.
\begin{enumerate}
\item[(A)] For every integer $D>0$ and every integer $R\ge1$, only finitely many $m\in M$ have $s_p(Dm)\le R$.
\item[(B)] For every ergodic $T_p$-invariant Borel probability $\mu$ on $\mathbb T$ of positive entropy, $(T_m)_*\mu$ converges weakly to Lebesgue probability as $m\to\infty$ in $M$.
\item[(C)] For every $d$, $B$ and $\delta$ as above with $0^d\in B$, the Hausdorff and packing dimensions of $E_\infty$ and of $E_{\rm all}$ all equal $\min(1,\delta/U)$.
\item[(D)] For $d=2$ and the diagonal target $B=\{(a,a):a\in\mathcal D\}$, $\dim_HE_\infty\le\min(1,\delta/U)$ for every $\delta$.
\end{enumerate}

\begin{theorem}[Circle measures]\label{thm:main}
For every prime $p$ and every infinite set $M$ of positive integers prime to $p$, conditions (A) and (B) are equivalent.
\end{theorem}

\begin{theorem}[Targets with the zero word]\label{thm:zero}
For every prime $p$ and every infinite set $M$ of positive integers prime to $p$, conditions (A) and (C) are equivalent.
\end{theorem}

\begin{theorem}[Diagonal test]\label{thm:diag}
For every prime $p$ and every infinite set $M$ of positive integers prime to $p$, conditions (A) and (D) are equivalent.
\end{theorem}

Condition (D) is the Hausdorff upper bound of (C) for one target, which counts changes between adjacent digits. Under (A) the upper bound holds for every target, also when the products are shifted by elements of fixed sets of packing dimension zero.

\begin{theorem}[Shifted words]\label{thm:shift}
Assume (A). Let $d$, $B$ and $\delta$ be as above, with or without $0^d\in B$, and let $J_m\subseteq\mathbb Z_p$, $m\in M$, be fixed sets of packing dimension zero. Let $E_J$ be the set of $x\in\mathbb Z_p$ such that for infinitely many $m\in M$ some $b\in J_m$ has $C(mx+b)\le\delta$. Then $E_J$ is empty for $\delta<c$, and
\[
 \begin{gathered}
 \dim_HE_J\le F_B(\delta),\qquad\dim_PE_J\le F_B(\delta),\\
 F_B(\delta)\le\min\Big(1,\frac\delta U\Big),
 \end{gathered}
\]
where
\[
 F_B(\delta)=\max\Big\{0,\min\Big\{1,\frac{\delta-c}{U-c}\Big\}\Big\}.
\]
\end{theorem}

The bound $F_B(\delta)$ is sharp when the multipliers have finitely many prime factors. The proof of (A) for such sets cites a finiteness theorem for unit equations, due to Evertse, Schlickewei and Schmidt~\cite{ess}, and needs only its case of rational coefficients and solutions.

\begin{theorem}[Finitely many prime factors]\label{thm:finite}
Suppose all prime factors of all elements of $M$ lie in a fixed finite set $S$ of primes with $p\notin S$. Then (A) holds, and for every $d$, $B$ and $\delta$ as above
\[
 \dim_HE_\infty=\dim_PE_\infty=F_B(\delta).
\]
\end{theorem}

\begin{corollary}[Powers of two in base three]\label{cor:ternary}
Let $p=3$, $M=\{2^n:n\ge0\}$ and $B=\{0,1\}$. For every $0\le\delta\le1$ the four dimensions of $E_\infty$ and $E_{\rm all}$ equal $\min(1,3\delta)$.
\end{corollary}

At $\delta=0$ the corollary concerns points whose products have digit $2$ with upper frequency zero. This is a larger set than the set of exact omission in Lagarias's conjecture, so the corollary at $\delta=0$ contains the statement of~\cite[Corollary~6.2]{iuz} that the set of infinitely many exact visits has Hausdorff and packing dimension zero. It does not contain the finite-visit statement of~\cite[Theorem~1.1]{iuz}. At $\delta\ge1/3$ the dimension is one, as for a typical point.

For targets without the zero word, Theorem~\ref{thm:finite} concerns $E_\infty$ only. Take $p=2$, $d=2$ and $B=\{(0,1)\}$, so a pair of adjacent bits is free only if it reads $0$ then $1$ from low to high. Then $U=\val{binU}$ and $c=\val{binc}$, attained by alternating bits, and for $M=\{3^n:n\ge0\}$ the set $E_\infty$ is empty for $\delta<\val{binc}$ and has both dimensions $\min(1,4\delta-2)$ for $\delta\ge\val{binc}$.

\paragraph{Scope.}
Condition (B) concerns ergodic measures of positive entropy. Badea and Grivaux~\cite[Theorem~1.5]{bg} show that for distinct integers $p,q\ge2$ a generic continuous $T_p$-invariant measure has $\limsup_n|\widehat\mu(q^n)|>0$. Positive entropy plays no role in their proof. By Theorems~\ref{thm:main} and~\ref{thm:finite}, when $p$ is prime and $q$ is prime to $p$ the ergodic measures among them have zero entropy. Condition (A) fails for the set of all positive integers prime to $3$, since $s_3(3^k+1)=2$. Correspondingly Abram and Lagarias~\cite[Theorem~1.9]{al} proved that their generalized exceptional set has positive Hausdorff dimension. It lies in $E_\infty$ for this $M$, $p=3$, $B=\{0,1\}$ and $\delta=0$. In fact for $M=\{3^{2k+1}+1:k\ge0\}$ their construction~\cite[Theorem~5.1]{al} gives $\dim_HE_{\rm all}\ge\frac12\log_3 2$ with these same parameters. Points with digits in $\{0,1\}$ at even positions and zeros at odd positions pass every test, since the odd shift makes the two supports disjoint. Thus (A) and (C) both fail already for this sequence. For targets without the zero word and general $M$ satisfying (A) we prove only the upper bound, and for sets $J_m$ we prove only an upper bound. The dimension results do not decide whether a specified point has infinitely many exact visits. In particular they do not settle the conjecture of Erd\H{o}s, discussed in~\cite{lag}, that $2^n$ has a ternary digit $2$ for every $n\ge9$, and they do not bound the last exception to it. Digit frequency carries no information on that question: every $2^n$ has finitely many nonzero digits, so $x=1$ lies in $E_{\rm all}$ already at $\delta=0$.

For individual powers, Saye~\cite{say} checks the conjecture over a finite range of exponents. Ren and Roettger~\cite{rr} study block frequencies in the finite ternary expansions and prove averages for leading digits. Holdum, Klausen and Rasmussen~\cite{hkr} bound the number of exponents below a cutoff for which the expansion has fewer than a prescribed number of digits $2$. Here the exponent selects a multiplier and the dimension is taken over $x\in\mathbb Z_3$.

There is some arithmetic overlap. Saye~\cite{say} reports that Dimitrov and Howe found only finitely many powers of two expressible as sums of at most $25$ distinct powers of three with positive signs. Allowing signs changes the question, since $3^k-1$ has $k$ digits $2$ and signed length two. Still, the period $2\cdot3^{k-1}$ of powers of two modulo $3^k$ in~\cite{say,hkr} gives the $D=1$, $R=2$ instance of (A) for $M=\{2^n:n\ge0\}$ and $p=3$. Indeed, $2^n>2$ of signed length at most two must be $3^k\pm1$ since one term is a unit. Squaring gives $3^{k-1}\mid n$, impossible for large $k$ since $n=O(k)$. Baker's logarithmic lower bound quoted in~\cite{rr} also excludes these two cases, since $|n\log2-k\log3|=O(3^{-k})$. For fixed $D,R$, the period shows that the exceptional exponents have density zero. Among $0\le n<3^k$ each residue of $D2^n$ modulo $3^{k+v_3(D)}$ occurs at most twice, and signed sums of length at most $R$ occupy only $O_{D,R}(k^R)$ residues. Condition (A) requires finiteness for every $D,R$.

\paragraph{Earlier work.}
For multipliers $q^n$ with $p$ and $q$ multiplicatively independent, Badea and Grivaux~\cite[Section~1.b]{bg} recall that Johnson and Rudolph~\cite{jr} proved Ces\`aro convergence of $(T_{q^n})_*\mu$ to Lebesgue probability for ergodic $\mu$ of positive entropy, and convergence along a sequence of Banach density one. Lindenstrauss, Meiri and Peres~\cite[Theorems~1.4 and~1.5]{lmp} prove Ces\`aro convergence, and normality in probability, whenever the $p$-adic collision exponent of the sequence is below two. When the exponent of $(c_n)$ is one, as for $c_n=q^n$ with $q>1$ prime to $p$, the sequence $(c_nx)$ is uniformly distributed modulo one for $\mu$-almost every $x$~\cite[Theorem~A and Proposition~4.1]{lmp}. They credit this to Meiri~\cite{meiri}, by methods of Host. These averaged statements allow sparse exceptions.

Badea and Grivaux~\cite[Section~3.c]{bg} state full convergence for linear recurrence sequences whose last coefficient is prime to $p$ and which have no nonconstant arithmetic subsequence. Consider $c_n=(pn+1)^2$. Its third differences vanish, so its recurrence coefficients are $3,-3,1$. Its successive gaps tend to infinity, ruling out any infinite nonconstant arithmetic subsequence. Thus it meets their conditions (a) and (b). Its characteristic polynomial $(X-1)^3$ has root $1$, but they give the root condition (a$'$) only as a sufficient test for (a). Now $c_{p^{k-1}}=p^{2k}+2p^k+1$ is a sum of four powers of $p$ for every $k\ge1$, so (A) fails for its set of values, and by Theorem~\ref{thm:main} so does (B). This objection concerns the implication printed there. We have not checked the original statement of Meiri to which they refer. For $q^n$ with $q>1$ prime to $p$ full convergence follows from Theorems~\ref{thm:main} and~\ref{thm:finite}. Theorem~\ref{thm:main} characterizes the sets $M$ along which full convergence holds for every such $\mu$. By Theorem~\ref{thm:finite} these include every infinite $M$ whose elements have their prime factors in a fixed finite set, such as $\{2^a5^b\}$ for $p=3$.

Some Bernoulli measures are covered by bounds of Blum and Epstein~\cite{be}, quoted in~\cite[Theorem~5.2]{bg}. Let $\mu$ be the law of a point whose base-$p$ digits are independent and equal to $j$ with probability $\theta_j>0$, and suppose that $\sum_j\theta_jz^j$ has no zero with $|z|=1$. Let $\psi(m)$ be the number of maximal blocks of digits $0$, plus the number of maximal blocks of digits $p-1$, plus the number of all other digits in the base-$p$ expansion of $m$. Then $\widehat\mu(m)\to0$ along a sequence exactly when $\psi(m)\to\infty$. A block of digits $p-1$ is a difference of two powers of $p$, so $s_p(m)\le\max(2,p-2)\,\psi(m)$, and (A) forces $\psi(Dm)\to\infty$ along $M$ for every $D>0$. Conversely, bounded signed length implies bounded $\psi$. Add the positive terms first, then subtract the negative ones, keeping all partial sums nonnegative. With leading zeros allowed, each carry or borrow exchanges a string of one extreme digit for the other and changes at most one more digit. This increases $\psi$ by at most a constant per term. Choose $\theta_0>1/2$ so the constant term dominates. The law is ergodic with positive entropy, and the lower Fourier bound at $Dm$ now gives (B)$\Rightarrow$(A). For $M=\{q^n:n\ge0\}$ with $q>1$ prime to $p$, the Bernoulli convergence attributed to Lyons and to Feldman and Smorodinsky in~\cite{bg} thus already gives (A).

For any Borel probability $\mu$ and multiplier set with consecutive ratios tending to one, Burton and Juschenko~\cite[Theorem~0.1]{bj} find a sequence of multipliers in the set along which the pushforwards converge weakly to a measure dominating Lebesgue probability times the upper entropy dimension of $\mu$. They impose no invariance. Condition (B) requires convergence to Lebesgue probability along the whole set.

Both the averaged result of~\cite{lmp} and the limit result of~\cite{bj} suffice for the $E_{\rm all}$ upper bound in Corollary~\ref{cor:ternary}. To see this, suppose $\dim_P E_{\rm all}>s>3\delta$. For each $K$ there are arbitrarily large $N$ with at least $3^{sN}$ prefixes passing the first $K$ tests at length $N$ with cost at most $\delta+1/K$. Otherwise grouping points by the cutoff after which these tests hold gives a countable cover by sets of upper box dimension at most $s$.

Choose a prefix $X$ uniformly among these and average the laws of the strings $X_{j-1}\cdots X_0 0^\infty$ over $1\le j\le N$. As $K,N\to\infty$ any limit is stationary and has entropy at least $s$. Indeed, summing the entropy bound by disjoint blocks of length $r$ over the $r$ offsets and using concavity gives $rsN\le NH_r+O(r^2)$ where $H_r$ is the base-three entropy of the first $r$ digits of the averaged law. Pass to the limit and then let $r$ grow. Projection to the circle preserves entropy since there are at most two expansions per point. Write $\mu$ for the projection. For each fixed $m=2^n$ we have $(T_m)_*\mu((2/3,1))\le\delta$ by the open-set inequality, since before passage to the limit membership requires digit $2$ at position $j-1$ of $mX$.

The positive-entropy components have total mass at least $s$ by affinity of entropy. Applying Ces\`aro convergence on these components gives $\delta\ge s/3$, a contradiction. Alternatively, $\{2^n3^a:n,a\ge0\}$ has consecutive ratios tending to one by density of $n\log_3 2$ modulo one. Invariance under $T_3$ keeps the same interval bound on this set, and ternary partitions give upper entropy dimension at least $s$. The limit in~\cite{bj} therefore gives the same contradiction. More generally, when $0^d\in B$, take the union of the interiors of the base-$p$ intervals for the reversed costly words in place of $(2/3,1)$. Its length is $U$. The same proof for $s<\dim_P E_{\rm all}$ gives $\delta\ge sU$ whenever $M$ contains a sequence of collision exponent below two, or $\{p^am:a\ge0,\ m\in M\}$ has consecutive ratios tending to one. In particular, for $0^d\in B$ and an enumeration of $M$ of collision exponent below two, the argument from~\cite[Theorem~1.4]{lmp} together with the elementary lower bound of Lemma~\ref{lem:run} gives $\dim_HE_{\rm all}=\min(1,\delta/U)$ without (A). For $E_\infty$ the successful multipliers can depend on the point, so the common tests used here are unavailable.

On the $p$-adic side, Lagarias~\cite[Theorem~1.5]{lag} proved the bound $1/2$ for the set of at least two exact visits, Abram, Bolshakov and Lagarias~\cite[Theorems~2.5 and~2.6]{abl} lowered the bound for infinitely many visits to $\log_3((1+\sqrt5)/2)$, and Iuzhakov~\cite{iuz} posted proofs that the dimensions of the set of at least $J$ exact visits tend to zero as $J\to\infty$, so that infinitely many visits give dimension zero~\cite[Theorem~1.1 and Corollary~6.2]{iuz}, and of the value $\frac12\log_32$ for the generalized set~\cite[Theorem~15.1]{iuz}. The zero dimension extends there to multipliers from a fixed finite-rank group of rational $3$-adic units~\cite[Remark~6.1]{iuz}. That manuscript is unrefereed and we have not checked its proofs. These results concern exact omission in base three.

Iuzhakov also treats moving targets~\cite[Theorem~17.1]{iuz}. For any prescribed sequence $\xi_n\in\mathbb Z_3$, the set of $x$ for which $2^nx+\xi_n$ omits $2$ infinitely often has Hausdorff and packing dimension zero. Theorem~\ref{thm:shift} with $J_{2^n}=\{\xi_n\}$, $B=\{0,1\}$ and $\delta=0$ includes this conclusion, since exact omission implies zero upper frequency. He allows a fixed finite number of choices per exponent by taking a finite union~\cite[Corollary~17.4]{iuz}. His parallel result for arbitrary real shifts and the periodic ternary Cantor target lies outside our theorems.

The case $\delta=0$ of the upper bound in Corollary~\ref{cor:ternary} also follows from~\cite[Lemma~8.1 and Proposition~9.2]{iuz}. Let $s>0$. For a suitable $K$ and suitable $c_1,\dots,c_K$, which are $K$ elements of a given infinite set of powers of two divided by one further element, the proposition bounds by $3^{sL+O(1)}$ the number of residues $x$ modulo $3^L$ such that the first $L$ digits of $x$ and of all $c_ix+\beta_i$ avoid $2$, uniformly in the shifts $\beta_i$. Fix these $c_i$, a number $\epsilon\in(0,1/2)$ and a cutoff after which each of the $K+1$ products, the one in the role of $x$ included, has at most $\epsilon L$ digits $2$ among its first $L$. Subtract one at each such digit. The at most $3^{((K+1)H_3(\epsilon)+o(1))L}$ patterns of these corrections enter the proposition only as shifts, where $H_3(\epsilon)=-\epsilon\log_3\epsilon-(1-\epsilon)\log_3(1-\epsilon)$. So each of the countably many pieces, one for each choice of multipliers and cutoff, has upper box dimension at most $s+(K+1)H_3(\epsilon)$. The same count allows shifts from sets $J_m$ of packing dimension zero. For $\eta>0$ cover each of the $K+1$ sets by countably many pieces of upper box dimension below $\eta$. On fixing one piece per set, the choices of shift residues add at most $(K+1)\eta$ to the dimension bound. Indeed, translating the reference product translates each other shift by the corresponding multiple of the same residue, and the estimate is uniform in these shifts. Take the countable union for packing dimension, let $\eta,\epsilon\to0$ with $K$ and $s$ fixed, then let $s\to0$. This deduction does not give the slope $3$ for positive $\delta$.

In fact the same argument from~\cite[Remark~6.1, Lemma~8.1 and Proposition~9.2]{iuz} gives $\dim_HE_J=\dim_PE_J=0$ for $p=3$, $d=1$, $\delta=0$, every nonempty proper $B$ and all the shift sets of Theorem~\ref{thm:shift} when $M$ satisfies the finite prime support hypothesis of Theorem~\ref{thm:finite}. In the proof of the lemma, replacing the group generated by two by the group generated by those primes preserves finite rank, so the unit equation still excludes infinitely many exact stops. Choose ternary digits $a<b$ with $B\subseteq\{a,b\}$. Replace each occurrence of the remaining digit by $a$. The positions alone specify these sparse corrections. Subtracting $a\sum_{j=0}^{L-1}3^j$ from each corrected prefix and dividing by the unit $b-a$ gives digits in $\{0,1\}$. This common affine change preserves the ratios $c_i$ and only changes the shifts in the count. Taking $J_m=\{0\}$ gives zero for both dimensions of $E_\infty$ and hence of $E_{\rm all}$.

Our method shares two ingredients with Iuzhakov's: the extraction of finitely many multipliers that are sums of unit multiples of powers of $p$ with widely separated exponents, and an entropy count along causally ordered windows. In any string of upper cost $c$, a word whose internal cost exceeds its length times $c$ by more than $d-1$ can occur only with frequency zero. Indeed, closing each gap between disjoint copies periodically loses at most $d-1$ starts, so disjoint copies have density zero. Greedy selection discards at most the word length in starts per copy. This suggests deleting a sparse set of windows in an avoidance argument. At positive excess cost such deletions need not be sparse. Our proofs of Theorems~\ref{thm:main}--\ref{thm:finite} use no result of that manuscript. The only theorem they cite as an input is the unit equation theorem~\cite{ess}, and they use it only to verify (A) for multipliers with prime factors in a fixed finite set.

\paragraph{Idea of the proof.}
Under (A), any infinite subset of $M$ contains $K$ multipliers that are sums of $r$ terms $a_lp^{e_l}$ with $p$-adic unit coefficients, common lower coefficients and widely separated exponents. A window of $q$ digits of $m_ix$ is then, up to a carry, the sum of $r$ windows, one of each unit multiple $a_lx$, at positions spaced by the exponents of $m_i$. An information count shows that, averaged over positions and over the $K$ multipliers, these windows may be resampled independently given their prefixes. Fix finitely many frequencies. The characters of these frequencies contract on such a sum when enough of the $r$ windows have final blocks of digits that are spread out given their prefixes. We choose the length of the final blocks first, then $r$, then $q$, then $K$. So if $x$ ranges over a set of $p^{tN}$ residues modulo $p^N$, the $K$ products together show costly words with frequency close to $c+(U-c)t$ at least. This proves the upper bounds, and the same scheme applied to the digits of a circle point proves (B). The converse directions use a point with independent digits at every position, equal to $1$ with small probability and to $0$ otherwise. When (A) fails, $Dm$ is a sum of boundedly many terms $\pm p^e$ for some $D$ and infinitely many $m$. On the circle this factors the character $e^{2\pi iDmz}$ into boundedly many factors close to one in mean. In $\mathbb Z_p$ it writes $Dmy$ as a signed sum of boundedly many shifted copies of the sparse digit sequence of $y$.

\paragraph{Outline.}
Section~\ref{sec:select} extracts finite lists of multipliers with separated $p$-adic structure under (A). Sections~\ref{sec:sample} and~\ref{sec:char} compare windows of products with independently resampled windows and bound their characters. Section~\ref{sec:circle} proves (A)$\Leftrightarrow$(B). Sections~\ref{sec:cost} and~\ref{sec:upper} prove Theorem~\ref{thm:shift}, Section~\ref{sec:lower} the lower bounds and (A)$\Rightarrow$(C), and Section~\ref{sec:diag} (D)$\Rightarrow$(A). Section~\ref{sec:finite} proves Theorem~\ref{thm:finite}. Section~\ref{sec:numbers} gives numerical illustrations.

\section{Separated rows}
\label{sec:select}
For $x\in\mathbb Z_p$ and $a\ge0$ let $[x]_a\in\{0,\dots,p^a-1\}$ be the residue of $x$ modulo $p^a$, so $[x]_0=0$. A unit is an element of $\mathbb Z_p$ with nonzero residue modulo $p$.

\begin{lemma}[Selection]\label{lem:select}
Assume (A) and fix integers $r\ge2$ and $q,K\ge1$. Every infinite $M'\subseteq M$ contains $K$ distinct elements
\begin{equation}\label{eq:rows}
 m_i=\sum_{l=1}^ra_{il}p^{e_{il}},\qquad E_i=e_{i1}>e_{i2}>\dots>e_{ir}=0,
\end{equation}
where all $a_{il}$ are units of $\mathbb Z_p$, the coefficients $a_{il}=a_l$ for $l\ge2$ do not depend on $i$, adjacent exponents differ by at least $q$, and the sets $\{e_{il}-e_{ih}:l<h\}$ for different $i$ are disjoint.
\end{lemma}

\begin{proof}
Start with a sequence of distinct elements of $M'$ and work from $l=r$ down to $l=2$. Initially the residual of $m$ is $m$ itself. At step $l$ write the residual as $p^{e_l(m)}v_l(m)$ with $v_l(m)$ a unit, and pass to a subsequence on which $v_l(m)$ converges to a unit $a_l$, by nesting subsequences that are constant modulo increasing powers of $p$ and taking a diagonal.

Suppose $v_l(m)=a_l$ for infinitely many of the retained $m$. On those rows the equations $\sum_{h=l}^rp^{e_h(m)}z_h=m$ have the common solution $z_h=a_h$ in $\mathbb Q_p$. Pick a basis of the rational span of the coefficient rows among the rows. This finite system has full row rank, so it has a rational solution. Every other row is a rational combination of basis rows, and evaluating at the common $p$-adic solution shows that its right side is the same combination. Hence the rational solution solves all rows. Multiplying by a common denominator $D>0$ gives integers $b_h$ with $Dm=\sum_hb_hp^{e_h(m)}$, so $s_p(Dm)\le\sum_h|b_h|$ for infinitely many $m$, contrary to (A).

So after discarding finitely many rows we have $v_l(m)\ne a_l$, and we subtract $p^{e_l(m)}a_l$ from the residual. The new exponent is $e_{l-1}(m)=e_l(m)+v_p(v_l(m)-a_l)$, and the gap $e_{l-1}(m)-e_l(m)$ is positive and tends to infinity. After step $2$ the remaining unit is the coefficient of role $1$. On the final subsequence every positive difference of exponents tends to infinity. Choose rows one at a time so that the smallest gap of the new row is at least $q$ and exceeds every difference already chosen. Then the difference sets are disjoint.
\end{proof}

\section{Resampling windows given their prefixes}
\label{sec:sample}
All entropies use base $p$. For a finite law $\pi$ let $H(\pi)=-\sum\pi\log_p\pi$, and $D_p(\pi\|\lambda)=\sum\pi\log_p(\pi/\lambda)$. Then
\begin{equation}\label{eq:pinsker}
 \|\pi-\lambda\|_1\le2\sqrt{\ln(p)\,D_p(\pi\|\lambda)} .
\end{equation}
Indeed $-\ln t\ge1-t$ at $t=\sqrt{\lambda/\pi}$ gives $\ln(p)D_p\ge\sum(\sqrt\pi-\sqrt\lambda)^2$, and Cauchy--Schwarz with $\sum(\sqrt\pi+\sqrt\lambda)^2\le4$ gives~\eqref{eq:pinsker}. Write $I(A;B\mid P)=H(A\mid P)-H(A\mid P,B)$ for the conditional mutual information, the mean divergence of the conditional joint law from the product of the conditional marginals. The chain rule gives $I(A,A';B\mid P)=I(A;B\mid P)+I(A';B\mid P,A)$. Hence adjoining variables on either side does not decrease the information, and replacing a side by a function of it and of $P$ does not increase it. Also $H(A)\le\log_p|\mathrm{range}(A)|$.

Let $X=(X_0,\dots,X_{N-1})$ have any law on $\mathcal D^N$ with $N\ge q$, and let $J=\{0,\dots,N-q\}$. Put
\[
 \begin{aligned}
 P_j&=(X_0,\dots,X_{j-1})&&(0\le j\le N),\\
 W_j&=(X_j,\dots,X_{j+q-1})&&(j\in J).
 \end{aligned}
\]
For each $j\in J$ let $Z_j$ be a function of $(P_j,W_j)$ with at most $Q$ values. Define $Y_j$ by drawing from the conditional law of $Z_j$ given $P_j$, at the actual prefix of $X$, with a uniform seed for each $j$ that is independent of the other seeds and of $X$. Given $X$ the draws $Y_j$ are independent.

\begin{lemma}[Sampling]\label{lem:sample}
Consider a finite family of tuples $\tau=(j_1,\dots,j_r)$ in $J$ with $j_{l+1}-j_l\ge q$. Suppose that for each role $l$ and position $j$ at most $K$ tuples have $j_l=j$, and that the sets $F_{\tau,l}=\{j_{l+1},\dots,j_r\}$ of these tuples are pairwise disjoint. For each $\tau$ let $f_\tau$ be a function of $P_{j_1}$ and of the letters at the positions of $\tau$ with complex values of modulus at most one. Then
\begin{equation}\label{eq:sample}
 \begin{aligned}
 &\frac1{KN}\sum_\tau|\mathbb Ef_\tau(Z)-\mathbb Ef_\tau(Y)|\le\Delta(K),\\
 &\Delta(K)=2\sqrt{\ln p}\inf_{0<\rho<1}\sum_{k=1}^{r-1}\sqrt{q\rho\log_pQ+\frac q{\sqrt{K\rho^k}}}.
 \end{aligned}
\end{equation}
For fixed $p,q,r,Q$, $\Delta(K)\to0$ as $K\to\infty$.
\end{lemma}

\begin{proof}
Replace the letters of a tuple one at a time, in decreasing order of role. At role $l$ write $j=j_l$, $F=F_{\tau,l}$ and $k=r-l$. Given $P_j$ the earlier letters and the test prefix are determined, since their windows end before $j$. Before the replacement the remaining pair is $(Z_j,Y_F)$. After it, its conditional law is the product of the conditional marginals, because the seed at $j$ is independent of $X$ and of the seeds at $F$. By~\eqref{eq:pinsker}, Cauchy--Schwarz over prefixes and monotonicity, the change of expectation is at most $2\sqrt{\ln(p)I_j(F)}$ with $I_j(S)=I(W_j;Y_S\mid P_j)$, and it vanishes for $k=0$.

For deterministic $S\subseteq J$, $0\le I_j(S)\le q$ and, by the chain rule along the full prefix,
\begin{equation}\label{eq:infosum}
 \sum_{j\in J}I_j(S)=\sum_{j\in J}\sum_{a=j}^{j+q-1}I(X_a;Y_S\mid P_a)\le qI(X;Y_S)\le q|S|\log_pQ .
\end{equation}
Now let $S$ contain each position independently with probability $\rho$. Fix a role with $k>0$ and let $D_j$ count the tuples with $j_l=j$ and $F_{\tau,l}\subseteq S$. These events are independent by disjointness, each of probability $\rho^k$, so for $n_j\le K$ tuples $D_j$ has mean $n_j\rho^k$ and variance at most $n_j\rho^k$. By monotonicity, $I_j\le q$ and~\eqref{eq:infosum},
\[
 \begin{aligned}
 \rho^k\sum_\tau I_{j_l}(F_{\tau,l})&\le\sum_j\mathbb E_S[D_jI_j(S)]\\
 &\le K\rho^k\sum_j\mathbb E_SI_j(S)+q\sum_j\mathbb E_S|D_j-\mathbb E_SD_j|\\
 &\le K\rho^{k+1}qN\log_pQ+qN\sqrt{K\rho^k}.
 \end{aligned}
\]
The centred term needs no independence between $D_j$ and $I_j(S)$. Divide by $KN\rho^k$, apply Cauchy--Schwarz to the square roots over at most $KN$ tuples and sum over roles.
\end{proof}

\section{Carries and characters}
\label{sec:char}
Regard $X$ also as the integer $\sum_{a<N}X_ap^a$, and put
\[
 w_{j,q}(x)=\frac{[x]_{j+q}-[x]_j}{p^j},\qquad e_h(z)=\exp(2\pi ihz).
\]
Take rows~\eqref{eq:rows} and fixed $b_i\in\mathbb Z_p$. For each $i$ and $E_i\le v\le N-q$ form the tuple with $j_l=v-e_{il}$, and the circle points
\[
 \begin{aligned}
 z_\tau&=p^{-q}w_{v,q}(m_iX+b_i),\\
 A_\tau&=p^{-q}\Big(w_{v,q}(b_i)+\sum_lw_{j_l,q}(a_{il}X)\Big)\pmod1 .
 \end{aligned}
\]
Then
\begin{equation}\label{eq:carry}
 \operatorname{dist}_{\mathbb T}(z_\tau,A_\tau)\le rp^{-q}.
\end{equation}
Indeed the $r$ shifted summands $p^{e_{il}}a_{il}X$ have their windows at $v$ as indicated, adding their $r+1$ residues below $p^v$, the intercept included, creates a carry between $0$ and $r$, and reduction modulo $p^q$ accounts for all higher carries. The argument uses canonical residues and applies to all $p$-adic units.

\begin{lemma}[Products]\label{lem:product}
There are variables $\widetilde A_\tau$ to which~\eqref{eq:sample} applies in place of $A_\tau$, for all circle tests bounded by one, with $Q=p^{qr}$. Given $X$, $\widetilde A_\tau$ has the law of the same scaled sum with its $r$ windows drawn independently from their conditional laws given $P_{j_l}$, at the actual prefixes.
\end{lemma}

\begin{proof}
For fixed $j_l=j$ each row determines at most one $v$. A common later position $j'>j$ in two rows would give the same positive difference $j'-j$ of exponents in both, which Lemma~\ref{lem:select} excludes. So the hypotheses of Lemma~\ref{lem:sample} hold. Use at every position the common vector $Z_j=(w_{j,q}(X),w_{j,q}(a_2X),\dots,w_{j,q}(a_rX))$, a function of $(P_j,W_j)$. In role $l\ge2$ project to component $l$. In role $1$ the test uses the first component $x$ and the prefix to output $[a_{i1}x+w_{j_1,q}(a_{i1}[X]_{j_1})]_q$, which equals $w_{j_1,q}(a_{i1}X)$. So only the earliest role uses a coefficient that depends on the row, and it is computed inside the test. Doing the same with $Y$ gives $\widetilde A_\tau$.
\end{proof}

\begin{lemma}[Characters]\label{lem:char}
Let $\mathcal H$ be a finite nonempty set of nonzero integers and $v_*=\max_{h\in\mathcal H}v_p(|h|)$. Let $q\ge L>v_*$ and $0<\alpha<1$. For $s=j+q-L$ let $G_j$ be an event determined by $P_s$ on which every set of at most $p^{v_*}$ final blocks of $L$ digits has conditional probability at most $1-\alpha$ given $P_s$. Put $b(j)=\mathbb P(G_j\mid P_j)$, $B_\tau=r^{-1}\sum_lb(j_l)$ and $\kappa=\frac\alpha2(1-\cos(2\pi/p^L))$. Then for $h\in\mathcal H$
\begin{equation}\label{eq:char}
 |\mathbb E(e_h(\widetilde A_\tau)\mid X)|\le\exp(-\kappa rB_\tau).
\end{equation}
\end{lemma}

\begin{proof}
For a unit $a=a_{il}$ at $j=j_l$, the conditional mean of the sampled phase given $X$ is $\mathbb E(e_h(p^{-q}w_{j,q}(aX))\mid P_j)$. Condition first on $P_s$. It fixes the low $q-L$ digits of the window, and the upper $L$ digits are the image of the input block $u$ under the permutation $u\mapsto[au+w_{s,L}(a[X]_s)]_L$. Up to a fixed phase the character is $e_h(u'/p^L)$ on the image $u'$. Its fibres have $p^{v_p(|h|)}$ elements, since equal phases mean congruence modulo $p^{L-v_p(|h|)}$, and this includes the case $p\mid h$. On $G_j$ two independent draws have equal phases with probability at most $1-\alpha$, and distinct phases are at circular distance at least $2\pi/p^L$. So the squared modulus of the conditional mean, the mean cosine of the phase difference, is at most $1-2\kappa$, and the modulus is at most $1-\kappa$. Averaging over $P_s$ given $P_j$ gives $1-\kappa b(j)$. The intercept contributes the phase factor $e_h(p^{-q}w_{v,q}(b_i))$, which has modulus one for every $b_i\in\mathbb Z_p$. Multiply over the independent windows and use $1-u\le e^{-u}$.
\end{proof}

We also use trigonometric polynomials that approximate a continuous function uniformly and have the same integral. Convolution with the Fej\'er kernel $n^{-1}|\sum_{j<n}e_j|^2$ gives them, real for real input.

\section{Circle measures}
\label{sec:circle}
Write $\xi_1,\xi_2,\dots$ for the base-$p$ digits of the representative of $z$ in $[0,1)$, terminating at ambiguous points. The digit shift represents $T_p$, and invariance and ergodicity pass to the digit process. Write $\xi_{a:b}$ for the block of digits from $a$ to $b$. The entropy of an invariant $\mu$ equals $\lim_nH(\xi_{1:n})/n$. For a finite partition, subadditivity gives the limit of the block entropies per symbol. Conversely, the cylinders generate the Borel sets, so a partition label with $k$ values is predicted from the first $l$ digits with error probability $t$ as small as we wish, and the entropy of $n$ labels is at most $H(\xi_{1:n+l-1})+n(H_p(t)+t\log_pk)$ with $H_p(t)=-t\log_pt-(1-t)\log_p(1-t)$.

\begin{lemma}[Small conditional atoms]\label{lem:atom}
For a stationary ergodic digit process of positive entropy,
\begin{equation}\label{eq:atom}
 \lim_{L\to\infty}\sup_{n\ge0}\mathbb E\max_{w\in\mathcal D^L}\mathbb P(\xi_{1:L}=w\mid\xi_{L+1:L+n})=0 .
\end{equation}
\end{lemma}

\begin{proof}
Let $T$ be the shift and $f_{a,n}=\mathbb P(\xi_1=a\mid\xi_{2:n+1})$. These are martingales in $n$ with bounded second moments, so they converge in $L^1$ and almost surely to limits $f_a$, which form a probability vector. The expected entropy of $(f_{a,n})_a$ is $H(\xi_{1:n+1})-H(\xi_{1:n})$, and its Ces\`aro averages tend to the entropy rate. So with positive probability the limit vector is not a point mass. With $g_n=\sum_a\mathbf1_{\xi_1=a}f_{a,n}$ and $g=\sum_a\mathbf1_{\xi_1=a}f_a$ we get $g_n\to g$ in $L^1$ and $\mathbb Eg=\mathbb E\sum_af_a^2<1$. Choose $b<1$ with $\mathbb P(g\le b)>0$. The event that $g\circ T^i\le b$ infinitely often is invariant and has positive probability by stationarity, so by ergodicity it has probability one. Hence $\prod_{i<L}g\circ T^i\to0$ almost surely and in mean.

For fixed $L$ let $\pi_{w,n}$ be the conditional probabilities in~\eqref{eq:atom}. The means $\mathbb E\sum_w\pi_{w,n}^2$ increase with $n$ and equal the expected conditional mass of the observed word. Factor it from the last digit to the first, conditioning each digit on all later observed digits. Stationarity gives $\mathbb E\sum_w\pi_{w,n}^2=\mathbb E\prod_{i=1}^Lg_{n+L-i}\circ T^{i-1}\to\mathbb E\prod_{i<L}g\circ T^i$. By Cauchy--Schwarz the expected maximum is at most the square root of the expected sum of squares, and the limiting product bounds all $n$ at once.
\end{proof}

\begin{proof}[Proof of (A)$\Rightarrow$(B)]
If (B) fails, uniform approximation by trigonometric polynomials gives an ergodic $\mu$ of positive entropy, a nonzero integer $h$, $a>0$ and an infinite $M'\subseteq M$ with $|\widehat\mu(hm)|\ge a$ for $m\in M'$, where $\widehat\mu(n)=\int e_n\,d\mu$. Fix $0<\epsilon<a/6$, take $\mathcal H=\{h\}$, and choose $L>v_*$ such that the supremum in~\eqref{eq:atom} is at most $\epsilon/(2p^{v_*})$. For each $N$ take $z$ of law $\mu$ and set $X_j=\xi_{N-j}(z)$ for $0\le j<N$. The last $L$ input digits of a window are the reversal of a block of circle digits and its prefix $P_s$ is the reversal of the following circle digits. By stationarity and~\eqref{eq:atom}, the expected largest conditional probability of a block is at most $\epsilon/(2p^{v_*})$, so by Markov's inequality it exceeds $1/(2p^{v_*})$ with probability at most $\epsilon$. Let $G_j$ be the event that it does not exceed this bound. This event is determined by $P_s$. Then~\eqref{eq:char} holds with $\alpha=1/2$, and $\mathbb Eb(j)\ge1-\epsilon$.

Choose $r\ge2$ with $\exp(-\kappa r/2)\le\epsilon$, then $q\ge L$ with $2\pi|h|(r+1)p^{-q}\le\epsilon$, then $K$ with $\Delta(K)\le\epsilon$ for $Q=p^{qr}$. Select rows~\eqref{eq:rows} from $M'$ by Lemma~\ref{lem:select}, fix them, and use $b_i=0$. For each tuple $\mathbb E(1-B_\tau)\le\epsilon$, so $\mathbb P(B_\tau<1/2)\le2\epsilon$ and $|\mathbb Ee_h(\widetilde A_\tau)|\le3\epsilon$ by~\eqref{eq:char}.

In place-value order $[X]_{v+q}/p^{v+q}$ is the truncation after $v+q$ digits of $T_p^{N-v-q}z$, and $z_\tau\equiv m_i[X]_{v+q}/p^{v+q}-[m_iX]_v/p^{v+q}$ on the circle. Replacing $z_\tau$ by $m_iT_p^{N-v-q}z$ costs at most $m_ip^{-v-q}+p^{-q}$. Invariance, \eqref{eq:carry} and the Lipschitz constant $2\pi|h|$ give $|\widehat\mu(hm_i)-\mathbb Ee_h(A_\tau)|\le\epsilon+2\pi|h|m_ip^{-v-q}$. Each row gives $N-q-E_i+1$ tuples, and the geometric tail summed over tuples and divided by $KN$ is $O(1/N)$. By Lemmas~\ref{lem:sample} and~\ref{lem:product},
\[
 a\frac{\#\{\tau\}}{KN}\le\frac1{KN}\sum_\tau|\widehat\mu(hm_i)|\le\epsilon+O(1/N)+\Delta(K)+3\epsilon .
\]
As $N\to\infty$ this gives $a\le5\epsilon$, a contradiction.
\end{proof}

\begin{proof}[Proof of (B)$\Rightarrow$(A)]
If (A) fails there are $D$, $R$ and infinitely many $m$ with
\begin{equation}\label{eq:signed}
 Dm=\sum_{\nu=1}^{l_m}\sigma_\nu p^{e_\nu},\qquad 1\le l_m\le R,\quad\sigma_\nu=\pm1,\quad e_\nu\ge0 .
\end{equation}
Let $\mu$ be the law of a point whose digits are independent, equal to $1$ with probability $\theta\in(0,1/2)$ and to $0$ otherwise. It is invariant because ambiguous expansions have probability zero, ergodic by the zero-one law for tail events, and of entropy $H_p(\theta)>0$. Factor $e_{Dm}(z)$ by~\eqref{eq:signed}. Telescoping, invariance and $|e_{\pm1}(u)-1|\le2\pi u$ for $0\le u<1$ give $|\widehat\mu(Dm)-1|\le2\pi R\,\mathbb Ez=2\pi R\theta/(p-1)$. For small $\theta$ this is below $1/2$, and the character $e_D$ contradicts (B), whether or not $p\mid D$.
\end{proof}

\section{Cost per digit}
\label{sec:cost}
\begin{lemma}[Cycles]\label{lem:cycle}
The least periodic mean cost $c$ exists and $0\le c<U<1$. Every word of length $w\ge d$ has mean cost over its $w-d+1$ internal starts at least $c-(p^{d-1}-1)/(w-d+1)$.
\end{lemma}

\begin{proof}
Take the words of length $d-1$ as vertices and one edge for each word of length $d$, from its prefix to its suffix, weighted by its cost. Periodic sequences give closed walks and conversely. Cutting off simple cycles at repeated vertices splits a walk into simple cycles and a path of at most $p^{d-1}-1$ edges. So the least periodic mean is the least mean of a simple cycle, which exists, and the lower bound for words follows. Every vertex has in-degree and out-degree $p$. Remove the loop of a constant word and split the remaining edges into cycles. The total mean is $U$, so $c\le U$, and equality would force every cycle, the loop included, to have mean $U$. A loop has mean $0$ or $1$, while $0<U<1$.
\end{proof}

In particular $C(y)\ge c$ for every $y$. Write $C_N$ for the finite cost before the $\limsup$.

\begin{proposition}[Finite entropy estimate]\label{prop:estimate}
For $0<\epsilon<1/4$ there are $r,q,K$ depending only on $p,d,B,\epsilon$ such that for all rows~\eqref{eq:rows}, all intercepts and all laws of $X$, for $N$ large,
\begin{equation}\label{eq:estimate}
 \frac1K\sum_i\mathbb EC_N(m_iX+b_i)\ge c+(U-c)\frac{H(X)}N-7\epsilon-O(1/N).
\end{equation}
The threshold for $N$ and the constant may depend on the rows only.
\end{proposition}

\begin{proof}
Take $w\ge d$ with $(p^{d-1}-1)/(w-d+1)\le\epsilon$. For $z\in[0,1)$ read $\lfloor p^wz\rfloor$ in $w$ digits from low to high and let $g(z)$ be the mean cost of its $w-d+1$ internal starts. Then $\int g=U$, $0\le g\le1$ and $g\ge c-\epsilon$. Lower $g$ near the $p^w$ partition points to a continuous $f\le g$ with $f\ge c-\epsilon$ and $\int f\ge U-\epsilon$. Take a real trigonometric polynomial $P$ within $\epsilon$ of $f$ with constant term $\int f$, let $\mathcal H$ be its nonzero frequencies together with $1$, and let $A$ be the sum of the moduli of its nonconstant coefficients.

Choose $L>v_*$ with $\log_p2+v_*\le\epsilon L/2$. Let $h_s(P_s)$ be the entropy of the conditional law of the input block of $L$ digits at $s=j+q-L$, and $G_j=\{h_s(P_s)\ge\epsilon L\}$. A set of at most $p^{v_*}$ blocks with outside probability $t$ gives entropy at most $\log_p2+v_*+tL$, so~\eqref{eq:char} holds with $\alpha=\epsilon/2$. Choose $r\ge2$ with $A\exp(-\kappa r\epsilon)\le\epsilon$, then $q\ge\max(L,w)$ so that $f$ varies by at most $\epsilon$ over distances $rp^{-q}$, then $K$ with $\Delta(K)\le\epsilon$ for $Q=p^{qr}$.

Where $B_\tau\ge\epsilon$, the conditional mean of $P(\widetilde A_\tau)$ given $X$ is within $\epsilon$ of its constant term by~\eqref{eq:char}, so that of $f(\widetilde A_\tau)$ is at least $U-3\epsilon$. Everywhere it is at least $c-\epsilon$. Hence
\begin{equation}\label{eq:good}
 \mathbb E(f(\widetilde A_\tau)\mid X)\ge c-3\epsilon+(U-c)\mathbf1_{B_\tau\ge\epsilon}.
\end{equation}
From $h_s/L\le\epsilon+\mathbf1_{G_j}$ and the chain rule, $\mathbb Eb(j)\ge L^{-1}\sum_{a=s}^{s+L-1}H(X_a\mid P_a)-\epsilon$. For a fixed row and role, $s$ runs once through an interval, every digit away from the ends is counted $L$ times, and the ends have total length at most $E_i+q+L$. Summing,
\[
 \frac1{KN}\sum_\tau\mathbb P(B_\tau\ge\epsilon)\ge\frac{H(X)}N-2\epsilon-O(1/N).
\]
The integer $\lfloor p^wz_\tau\rfloor$ gives the upper $w$ digits of the output window, read from position $v+q-w$. In one row a costly start lies in at most $w-d+1$ of these words. With $g\ge f$, \eqref{eq:carry} and Lemma~\ref{lem:sample},
\[
 \begin{aligned}
 \frac1K\sum_i\mathbb EC_N(m_iX+b_i)&\ge\frac1{KN}\sum_\tau\mathbb Eg(z_\tau)\\
 &\ge\frac1{KN}\sum_\tau\mathbb Ef(\widetilde A_\tau)-2\epsilon .
 \end{aligned}
\]
There are $KN-O(1)$ tuples. Inserting~\eqref{eq:good} and the count loses at most $3\epsilon+2\epsilon(U-c)+O(1/N)$. The intercepts enter only through phases, translations and~\eqref{eq:carry}.
\end{proof}

\section{Upper bounds}
\label{sec:upper}
A residue class modulo $p^N$ has diameter $p^{-N}$. Covering a set by the classes it meets shows that its Hausdorff dimension is at most its upper box dimension, and countable stability of Hausdorff dimension gives $\dim_H\le\dim_P$. Both are at most one.

\begin{proof}[Proof of Theorem~\ref{thm:shift}]
Below $c$ the set is empty by Lemma~\ref{lem:cycle}. Let $\delta\ge c$, $\eta>\delta$, choose $\epsilon$ and then $r,q,K$ by Proposition~\ref{prop:estimate}. Call a list of $K$ elements of $M$ admissible if it has a representation~\eqref{eq:rows}, and fix one for each admissible list. There are countably many lists.

For a list and intercept residues modulo $p^N$, let $\mathcal X_N$ be the set of input residues with $C_N(m_iX+b_i)\le\eta$ for all $i$. If it is not empty, give it the uniform law, so $H(X)=\log_p|\mathcal X_N|$, and~\eqref{eq:estimate} gives
\begin{equation}\label{eq:count}
 |\mathcal X_N|\le p^{N(\eta-c+7\epsilon)/(U-c)+O(1)}
\end{equation}
uniformly in the intercepts. If $\mathcal X_N$ is empty,~\eqref{eq:count} is trivial. For $\zeta>0$ cover each $J_m$ by countably many pieces of upper box dimension at most $\zeta$. A point of $E_J$ has infinitely many successful multipliers, among which Lemma~\ref{lem:select} finds an admissible list. Choose a successful intercept for each entry, a piece containing it, and $N_0$ such that all finite costs are at most $\eta$ for $N\ge N_0$. The groups of points that share the list, the $K$ pieces and $N_0$ form a countable cover of $E_J$. In one group the intercept tuples modulo $p^N$ number at most $p^{N(K\zeta+o(1))}$, so by~\eqref{eq:count} its upper box dimension is at most $K\zeta+(\eta-c+7\epsilon)/(U-c)$. Let $\zeta\to0$ at fixed $K$, then $\eta\downarrow\delta$ and $\epsilon\downarrow0$. With the bound one this gives $F_B(\delta)$. For $c\le\delta\le U$, $F_B(\delta)\le\delta/U$ is equivalent to $c(U-\delta)\ge0$.
\end{proof}

Taking all $J_m=\{0\}$ gives the upper bounds for $E_\infty$ and $E_{\rm all}$. If $0^d\in B$, then $c=0$ and $F_B(\delta)=\min(1,\delta/U)$.

\section{Lower bounds}
\label{sec:lower}
For bounded independent identically distributed variables the means converge almost surely, by Chebyshev's inequality along squares. For independent uniform digits the cost per digit therefore tends to $U$, since in each residue class of starts modulo $d$ the words are independent. If a probability $\nu$ on $\mathbb Z_p$ gives full measure to $E$ and almost surely
\begin{equation}\label{eq:mass}
 \liminf_N-\frac1N\log_p\nu([x]_N+p^N\mathbb Z_p)\ge t,
\end{equation}
then $\dim_HE\ge t$, since every set of diameter $p^{-N}$ lies in a residue class modulo $p^N$.

\begin{lemma}[Runs]\label{lem:run}
Let $\mathcal M$ be a countable set of positive integers prime to $p$, $y\in\mathbb Z_p$ and $c'\in[0,1]$, and suppose that for each $m\in\mathcal M$
\begin{equation}\label{eq:runcost}
 nC_n(my+k)=nc'+O_m(1)\qquad(n\ge1,\ 0\le k<m).
\end{equation}
For $0\le t\le1$ the set of $x$ with $\lim_NC_N(mx)=tU+(1-t)c'$ for all $m\in\mathcal M$ has Hausdorff dimension at least $t$.
\end{lemma}

\begin{proof}
Build $x$ from low to high. At stage $j\ge1$ place $\lfloor tj\rfloor$ independent uniform digits and then the first $j-\lfloor tj\rfloor$ digits of $y$. Up to position $N$ there are $O(\sqrt N+1)$ runs, the number of free digits is $f_N=tN+O(\sqrt N+1)$, and every occupied class modulo $p^N$ has probability $p^{-f_N}$. Fix $m$. At position $a$ the incoming carry is $k=\lfloor m[x]_a/p^a\rfloor\in\{0,\dots,m-1\}$, and an output block over a run of length $n$ with value $u$ equals $[mu+k]_n$. So a copied run has the cost~\eqref{eq:runcost}. On a free run the block map is a permutation modulo $p^n$, so the free output blocks, concatenated, are independent uniform digits. Joining and cutting runs changes the count by at most $d-1$ per cut, and the copied runs contribute $(N-f_N)c'+O_m(\sqrt N+1)$. Divide by $N$ and apply~\eqref{eq:mass}.
\end{proof}

\begin{proof}[Proof of (A)$\Rightarrow$(C)]
Let $0^d\in B$, take $y=0$ and $\mathcal M=M$. Each $k$ in~\eqref{eq:runcost} has eventually zero digits, so $c'=0$ works. With $t=\min(1,\delta/U)$ Lemma~\ref{lem:run} gives $\dim_HE_{\rm all}\ge\min(1,\delta/U)$, and $E_{\rm all}\subseteq E_\infty$. Section~\ref{sec:upper} gives the matching upper bounds for both dimensions.
\end{proof}

\section{The diagonal test}
\label{sec:diag}
\begin{proof}[Proof of (D)$\Rightarrow$(A)]
Assume~\eqref{eq:signed} for infinitely many $m$, and let $d=2$ and $B=\{(a,a):a\in\mathcal D\}$ as in (D), so $U=1-1/p$. Choose independent $p$-adic digits $y_j\in\{0,1\}$ equal to $1$ with probability $\theta\in(0,1/2)$ and put $x=Dy$. For each such $m$ the raw coefficient of $p^j$ in $mx$ is $z_j=\sum_\nu\sigma_\nu y_{j-e_\nu}$, with $y_j=0$ for $j<0$. Almost surely the nonzero coefficients have upper density at most $R\theta$. Normalize by $k_0=0$, $k_{j+1}=\lfloor(z_j+k_j)/p\rfloor$ and $d_j=z_j+k_j-pk_{j+1}\in\mathcal D$. These are the digits of $mx$, and $|k_j|\le R+1$. Fix $b\ge1$ with $p^b>R+1$. After $b$ consecutive zero coefficients the carry is $0$ or $-1$, and it stays there as long as the coefficients remain zero, giving constant digits $0$ or $p-1$. So for $j\ge b$ a change between $d_j$ and $d_{j+1}$ needs a nonzero coefficient in $[j-b,j+1]$, and the upper change frequency is at most $C_R\theta$ with $C_R=(b+2)R$, simultaneously for all such $m$. Hence $x\in E_\infty$ almost surely for $\delta=C_R\theta\le1$.

If $h$ of the first $N$ digits of $y$ are $1$, the class of $y$ modulo $p^N$ has probability $\theta^h(1-\theta)^{N-h}$. Its negative logarithm divided by $N$ tends to $H_p(\theta)$ almost surely. For $N>v_p(D)$ the preimage of the class of $Dy$ modulo $p^N$ under multiplication by $D$ is the class of $y$ modulo $p^{N-v_p(D)}$. So~\eqref{eq:mass} gives $\dim_HE_\infty\ge H_p(\theta)$. Since $H_p(\theta)/\theta\ge\log_p(1/\theta)$, a small $\theta$ gives $C_R\theta<U$ and $H_p(\theta)>C_R\theta/U$, contradicting (D).
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main}, \ref{thm:zero} and~\ref{thm:diag}]
Section~\ref{sec:circle} proves (A)$\Leftrightarrow$(B), Section~\ref{sec:lower} proves (A)$\Rightarrow$(C), (C)$\Rightarrow$(D) is immediate, and Section~\ref{sec:diag} proves (D)$\Rightarrow$(A).
\end{proof}

\section{Finitely many prime factors}
\label{sec:finite}
\begin{lemma}[Unit equations]\label{lem:unit}
If all prime factors of elements of $M$ lie in a finite set $S$ with $p\notin S$, then (A) holds.
\end{lemma}

\begin{proof}
We use the following consequence of~\cite[Theorem~1.1]{ess}: for nonzero complex $a_i$ and a finitely generated subgroup $\Gamma$ of $(\mathbb C^\times)^n$, only finitely many $x\in\Gamma$ satisfy $\sum_ia_ix_i=1$ with $\sum_{i\in I}a_ix_i\ne0$ for every nonempty $I$. We need it only for rational $a_i$ and rational $x_i$ whose numerators and denominators have prime factors in a fixed finite set. It is the external input of this section. If (A) failed,~\eqref{eq:signed} would hold with fixed $D$ and $R$ for infinitely many $m$. In each of these sums delete nonempty vanishing subsums repeatedly. Since $Dm>0$ at least one term remains. Pass to an infinite subfamily with the same length $n$ and signs, and put $G=\langle S\cup\{p\}\rangle\le\mathbb Q_{>0}^\times$, $\Gamma=G^n$, $a_i=\sigma_i/D$ and $x_i=p^{e_i}/m$. Then $\Gamma$ is finitely generated, the tuples solve a nondegenerate equation, and the theorem leaves finitely many tuples (for $n=1$ directly). But $v_p(x_1)=e_1$, so $m=p^{v_p(x_1)}/x_1$ is determined by the tuple, a contradiction.
\end{proof}

\begin{lemma}[Periodic targets]\label{lem:periodic}
Under the hypothesis of Lemma~\ref{lem:unit}, for each $B$ there are costs $c'\ge c$ arbitrarily close to $c$, each with an infinite $\mathcal M\subseteq M$ and a $y$ satisfying~\eqref{eq:runcost}.
\end{lemma}

\begin{proof}
Start from a minimizing periodic sequence. Take a prime $\ell>\max(S\cup\{d,2\})$, put $P=p^\ell-1$ and let $g$ be the largest divisor of $P$ composed of primes in $S$. If $s\in S$ divides $P$, the order of $p$ modulo $s$ divides $\ell$ and is at most $s-1$, so it is one. For such $s$, $P/(p-1)\equiv\ell\not\equiv0\pmod s$. Hence $g\mid p-1$. Take the first $\ell$ digits of the minimizing sequence and fix $b$ with $p^b>3(p-1)$, $\ell>b$. Changing the lowest $b$ digits gives $p^b$ consecutive integers in $[0,P]$, among them a multiple $A$ of $g$ with $0<A<P$. The periodic sequence with period word $A$ has mean cost $c'$ with $c\le c'\le c+O(1/\ell)$.

Put $H=P/g>1$. All $m\in M$ are units modulo $H$, so an infinite $\mathcal M\subseteq M$ lies in one class $a\bmod H$. Solve $az\equiv A/g\pmod H$ with $0<z<H$, put $C_0=gz$, so $mC_0\equiv A\pmod P$ on $\mathcal M$, and $y=-C_0/P\in\mathbb Z_p$. For $m\in\mathcal M$ and $0\le k<m$,
\[
 my+k=-\frac AP+\Big(k-\frac{mC_0-A}P\Big),\qquad -\frac AP=A\sum_{j\ge0}p^{\ell j}.
\]
The bracket is an integer and the series repeats the word of $A$, which has a digit above $0$ and a digit below $p-1$. Adding an integer changes finitely many digits. So the output agrees with the periodic word beyond a cutoff that is uniform in the $m$ possible carries, which gives~\eqref{eq:runcost}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite} and Corollary~\ref{cor:ternary}]
Lemma~\ref{lem:unit} gives (A) and Theorem~\ref{thm:shift} the upper bounds. For $c<\delta<U$ take Lemma~\ref{lem:periodic} with $c'<\delta$ and Lemma~\ref{lem:run} with $t=(\delta-c')/(U-c')$. The resulting set lies in $E_\infty$ because $\mathcal M$ is infinite. Letting $c'\to c$ gives the lower bound $(\delta-c)/(U-c)$. For $\delta\ge U$ take $t=1$. At $\delta\le c$ the upper bound is zero. For the corollary, $S=\{2\}$, $B=\{0,1\}$ contains the zero digit and $U=1/3$, and Theorem~\ref{thm:zero} gives all four dimensions.
\end{proof}

\section{Numerical illustrations}
\label{sec:numbers}
No proof uses these computations. The script \texttt{compute.py} recomputes the numbers below exactly, except the Fourier products, which it evaluates in floating point after reducing each phase in integers.

For $p=2$, $d=2$ and $B=\{(0,1)\}$ it finds the least cycle mean $c=\val{binc}$ by enumerating the simple cycles of the graph of Lemma~\ref{lem:cycle}, and $U=\val{binU}$. At $\delta=\val{bindelta}$ the formula gives $F_B(\delta)=\val{binF}$.

Let $\mu$ be the law of $\sum_{j\ge1}\xi_j3^{-j}$ with independent digits equal to $1$ with probability $1/4$ and to $0$ otherwise. Then $|\widehat\mu(t)|=\prod_{j\ge1}|3+e_1(t/3^j)|/4$. Along $t=2^k$ the coefficients tend to zero by Theorems~\ref{thm:main} and~\ref{thm:finite}. At $t=3^k-1$, where $s_3(t)=2$, they tend to $|\widehat\mu(1)|^2\approx\val{controllimit}$. Over $\val{kmin}\le k\le\val{kmax}$ the script finds $\max|\widehat\mu(2^k)|<\val{maxpow}$ and $\min|\widehat\mu(3^k-1)|>\val{mincontrol}$.

\section{Scope and reproducibility}
\label{sec:scope}
The Lean 4 statements compare with Theorems~\ref{thm:main}, \ref{thm:zero}, \ref{thm:diag}, \ref{thm:shift} and~\ref{thm:finite} and with Corollary~\ref{cor:ternary}. They take no external hypothesis. For targets without the zero word, $F_B(\delta)$ is an upper bound for every $M$ satisfying (A), and Theorem~\ref{thm:finite} proves it sharp for $E_\infty$ when the prime factors of the elements of $M$ lie in a fixed finite set without $p$. For this step the written proof cites~\cite{ess}. Lean proves the rational case it needs from the unit equation theorem over number fields in Stephan's library Subspace-Theorems~\cite{ste}, whose files are included in the package. The numerical illustrations of Section~\ref{sec:numbers} are outside the Lean statements.

This paper's public repository contains the Lean sources, \texttt{axioms.out}, \texttt{fidelity.json} and \texttt{receipt.json}, together with \texttt{compute.py}. Tyler B. Hughes directed the work. AI systems developed the mathematics, formalized the proofs and drafted and checked the paper. No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy} ($2292$ declarations axiom-checked in the sealed snapshot, plus $64$ generated lemmas; $2240$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $6$ of $6$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $6$ of $16$ ($38\%$) proved in pure-kernel Lean~4; $10$ written, left out of the Lean counts (the Lean files may also prove some of these).
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 6/6 exact (automated check only). Witnesses (SignedPowerCriterionEquidistributionPositiveEntropy/axioms.out): 6 of 6 selected theorem binder-inhabitation checks, using 2 distinct witness declarations, and 2 selected standalone sanity checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($15$ definitions, $2$ theorem signatures), $6$ of $6$ selected theorem binder-inhabitation checks, using $2$ distinct witness declarations, and $2$ selected standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/signed-powers-equidistribution-circle}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Circle measures & Lean Kernel & \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}signed\penalty1000{}Power\penalty1000{}Equivalences} \\
Theorem~\ref{thm:zero}: Targets with the zero word & Lean Kernel & \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}signed\penalty1000{}Power\penalty1000{}Equivalences} \\
Theorem~\ref{thm:diag}: Diagonal test & Lean Kernel & \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}signed\penalty1000{}Power\penalty1000{}Equivalences} \\
Theorem~\ref{thm:shift}: Shifted words & Lean Kernel & \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}signed\penalty1000{}Power\penalty1000{}Equivalences} \\
Theorem~\ref{thm:finite}: Finitely many prime factors & Lean Kernel & \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}signed\penalty1000{}Power\penalty1000{}Criterion} \\
Corollary~\ref{cor:ternary}: Powers of two in base three & Lean Kernel & \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}signed\penalty1000{}Power\penalty1000{}Criterion} \\
Lemma~\ref{lem:select}: Selection & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}selection}) \\
Lemma~\ref{lem:sample}: Sampling & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}role\_\allowbreak{}error, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}role\_\allowbreak{}error\_\allowbreak{}small, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}observed\_\allowbreak{}role}) \\
Lemma~\ref{lem:product}: Products & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}product\_\allowbreak{}role, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}product\_\allowbreak{}bound}) \\
Lemma~\ref{lem:char}: Characters & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}conditional\_\allowbreak{}phase, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}draw\_\allowbreak{}contraction}) \\
Lemma~\ref{lem:atom}: Small conditional atoms & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}predict\_\allowbreak{}or\_\allowbreak{}expand, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}small\_\allowbreak{}branches, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}unpredictable\_\allowbreak{}index}) \\
Lemma~\ref{lem:cycle}: Cycles & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}cycle\_\allowbreak{}attained, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}cycle\_\allowbreak{}lt\_\allowbreak{}uniform, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}internal\_\allowbreak{}average}) \\
Proposition~\ref{prop:estimate}: Finite entropy estimate & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}finite\_\allowbreak{}estimate}) \\
Lemma~\ref{lem:run}: Runs & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}prescribed\_\allowbreak{}code, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}decoder\_\allowbreak{}on\_\allowbreak{}dimension}) \\
Lemma~\ref{lem:unit}: Unit equations & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}unit\_\allowbreak{}equation\_\allowbreak{}obstruction, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}rational\_\allowbreak{}unit\_\allowbreak{}finiteness}) \\*
Lemma~\ref{lem:periodic}: Periodic targets & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}adjusted\_\allowbreak{}period, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}common\_\allowbreak{}preimage, Signed\penalty1000{}Power\penalty1000{}Criterion\penalty1000{}Equidistribution\penalty1000{}Positive\penalty1000{}Entropy.\allowbreak{}repeated\_\allowbreak{}carries}) \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{binF}{1/2}{%
  \ifstrequal{#1}{binU}{3/4}{%
  \ifstrequal{#1}{binc}{1/2}{%
  \ifstrequal{#1}{bindelta}{5/8}{%
  \ifstrequal{#1}{controllimit}{0.39458}{%
  \ifstrequal{#1}{kmax}{128}{%
  \ifstrequal{#1}{kmin}{64}{%
  \ifstrequal{#1}{maxpow}{6\cdot10^{-5}}{%
  \ifstrequal{#1}{mincontrol}{0.394}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{kmax}{one hundred twenty-eight}{%
  \ifstrequal{#1}{kmin}{sixty-four}{%
  \textbf{[MISSING WORD: #1]}}}%
}

%% file: main.bbl
\begin{thebibliography}{99}
\bibitem{al} W. C. Abram and J. C. Lagarias, \emph{Intersections of multiplicative translates of 3-adic Cantor sets}, J. Fractal Geom. 1 (2014), no.~4, 349--390, published 6 January 2015, \href{https://arxiv.org/abs/1308.3133}{arXiv:1308.3133}, doi:\href{https://doi.org/10.4171/JFG/11}{\nolinkurl{10.4171/JFG/11}}.
\bibitem{abl} W. C. Abram, A. Bolshakov and J. C. Lagarias, \emph{Intersections of multiplicative translates of 3-adic Cantor sets II: two infinite families}, Exp. Math. 26 (2017), no.~4, 468--489, published online 20 September 2016, \href{https://arxiv.org/abs/1508.05967}{arXiv:1508.05967}, doi:\href{https://doi.org/10.1080/10586458.2016.1205532}{\nolinkurl{10.1080/10586458.2016.1205532}}.
\bibitem{bg} C. Badea and S. Grivaux, \emph{Around Furstenberg's times $p$, times $q$ conjecture: times $p$-invariant measures with some large Fourier coefficients}, Discrete Anal. 2024:10, \href{https://arxiv.org/abs/2303.01089}{arXiv:2303.01089}.
\bibitem{be} J. R. Blum and B. Epstein, \emph{On the Fourier--Stieltjes coefficients of Cantor-type distributions}, Israel J. Math. 17 (1974), 35--45, doi:\href{https://doi.org/10.1007/BF02756822}{\nolinkurl{10.1007/BF02756822}}.
\bibitem{bj} P. Burton and K. Juschenko, \emph{Rudolph--Johnson without dynamics: endomorphic rigidity on the circle}, \href{https://arxiv.org/abs/2610.07317}{arXiv:2610.07317} (2026).
\bibitem{ess} J.-H. Evertse, H. P. Schlickewei and W. M. Schmidt, \emph{Linear equations in variables which lie in a multiplicative group}, Ann. of Math. 155 (2002), 807--836, \href{https://arxiv.org/abs/math/0409604}{arXiv:math/0409604}, doi:\href{https://doi.org/10.2307/3062133}{\nolinkurl{10.2307/3062133}}.
\bibitem{hkr} S. T. Holdum, F. R. Klausen and P. M. R. Rasmussen, \emph{Powers in prime bases and a problem on central binomial coefficients}, \href{https://arxiv.org/abs/2601.09510}{arXiv:2601.09510} (2026).
\bibitem{iuz} T. Iuzhakov, \emph{Zero dimension for the real exceptional set and vanishing 3-adic nesting constants}, working revision of 5 December 2026 following version 4.0.0, \url{https://github.com/ppadfoot/lagarias-zero-dimension}.
\bibitem{jr} A. S. A. Johnson and D. J. Rudolph, \emph{Convergence under $\times_q$ of $\times_p$ invariant measures on the circle}, Adv. Math. 115 (1995), 117--140.
\bibitem{lag} J. C. Lagarias, \emph{Ternary expansions of powers of 2}, J. Lond. Math. Soc. 79 (2009), 562--588, \href{https://arxiv.org/abs/math/0512006}{arXiv:math/0512006}, doi:\href{https://doi.org/10.1112/jlms/jdn080}{\nolinkurl{10.1112/jlms/jdn080}}.
\bibitem{lmp} E. Lindenstrauss, D. Meiri and Y. Peres, \emph{Entropy of convolutions on the circle}, Ann. of Math. 149 (1999), 871--904, \href{https://arxiv.org/abs/math/9905213}{arXiv:math/9905213}.
\bibitem{meiri} D. Meiri, \emph{Entropy and uniform distribution of orbits in $\mathbb T^d$}, Israel J. Math. 105 (1998), 155--183.
\bibitem{rr} X. Ren and C. Roettger, \emph{Ternary digits of powers of two}, \href{https://arxiv.org/abs/2511.03861}{arXiv:2511.03861} (2025).
\bibitem{say} R. I. Saye, \emph{On two conjectures concerning the ternary digits of powers of two}, \href{https://arxiv.org/abs/2202.13256}{arXiv:2202.13256} (2022).
\bibitem{ste} R. Stephan, \emph{Subspace-Theorems}, Lean 4 library, commit e345643 (2026), \url{https://github.com/rwst/Subspace-Theorems}.
\end{thebibliography}
